\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=72bp,vmargin=72bp]{geometry}
\usepackage{amsmath,amsthm}
\makeatletter
\providecommand{\IfClassLoadedTF}{\@ifclassloaded}
\makeatother
\IfFileExists{latexml.sty}{\usepackage{latexml}}{\newif\iflatexml}
\iflatexml\else%

\newtheoremstyle{statementstyle}{0pt}{0pt}{\normalfont}{}{}{}{\newline}{%
\Heading{\thmname{#1}\thmnumber{~#2}}{\thmnote{#3}}}
\NewCommandCopy{\Declare}{\newtheorem}
\RenewDocumentCommand{\newtheorem}{s m}{%
  \theoremstyle{statementstyle}
  \AddToHook{env/#2/before}{
  \begin{statementframe}}
    \AddToHook{env/#2/after}{
  \end{statementframe}}
  \IfBooleanTF{#1}{\Declare*{#2}}{\Declare{#2}}%
}
\fi
\newcommand{\PaperTitle}{Reading polynomial systems from one count of finite groups}
\newcommand{\PaperAuthor}{Karan Tandon}
\newcommand{\PaperDepartment}{Department of Computer Science}
\newcommand{\PaperUniversity}{Princeton University}
\newcommand{\PaperEmail}{kt4454@cs.princeton.edu}
\newcommand{\PaperDate}{2 January 2027}

\usepackage{amsmath,amssymb}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}

\newcommand{\CorrespondingAuthor}{\href{mailto:\PaperEmail}{\PaperAuthor}}
\iflatexml\else%
\usepackage{fix-cm}
\usepackage[T1]{fontenc}
\usepackage{tgpagella}
\usepackage[scale=0.94]{FiraSans}
\usepackage[scale=0.94]{FiraMono}
\usepackage{libertinust1math}
\usepackage[stretch=35]{microtype}
\usepackage{ragged2e}
\newcommand{\HeadingEmphasis}{\sffamily\bfseries}
\AddToHook{begindocument/end}{%
  \fontdimen3\font=1.5\fontdimen3
  \fontdimen4\font=1.5\fontdimen4
}
\AtBeginDocument{%
  \let\Normal\normalsize
  \renewcommand{\normalsize}{\Normal\fontsize{12bp}{16bp}\selectfont}
  \normalsize
  \justifying{}
  \setlength{\emergencystretch}{2em}
  \setlength{\parindent}{15bp}
}

\usepackage{mdframed}
\newlength{\RuleWidth}
\newlength{\StatementInset}
\newcounter{statementnumber}[section]
\renewcommand{\thestatementnumber}{\thesection.\arabic{statementnumber}}
\makeatletter
\newcommand{\AfterHeading}{\@afterindentfalse\@afterheading}
\makeatother
\newmdenv[
  leftline=true,rightline=false,topline=false,bottomline=false,
  linecolor=accent,linewidth=\RuleWidth,
  innerleftmargin=\dimexpr\StatementInset-\RuleWidth\relax,
  innerrightmargin=0pt,innertopmargin=0pt,innerbottommargin=0pt,
  skipabove=12bp,skipbelow=12bp
]{statementframe}
\newcommand{\Heading}[2]{%
  {\sffamily\fontsize{14bp}{20bp}\selectfont
    {\bfseries\color{accent}#1}\hspace{9.1bp}%
  \HeadingEmphasis{}#2}%
}

\renewenvironment{proof}[1][\proofname]{%
  \par\addvspace{12bp}
  \pushQED{\qed}%
  \noindent{\sffamily\bfseries\color{accent}#1.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}
\newenvironment{statementblock}[3]{%
  \begin{statementframe}
    \refstepcounter{statementnumber}\label{thm:#2}
    \noindent\hypertarget{result:#2}{}%
    \bookmark[rellevel=1,keeplevel,dest=result:#2]
    {#1 \thestatementnumber\space #3}%
    \Heading{#1~\thestatementnumber}{#3}\par
    \nobreak\vspace{4bp}%
    \AfterHeading%
  }{%
  \end{statementframe}%
}

\newenvironment{namedproof}[3]{%
  \par\addvspace{12bp}
  \pushQED{\qed}
  \noindent\hypertarget{proof:#2}{}\label{proof:#2}%
  {\sffamily\bfseries\hyperlink{result:#2}{#3 of
  #1~\ref*{thm:#2}}.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}

\usepackage{xcolor,titlesec,fancyhdr}
\usepackage{tikz}
\usepackage{caption}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{accent}{HTML}{00605A}
\definecolor{secondaryink}{HTML}{525252}
\definecolor{ink}{HTML}{171717}
\newcommand{\TableLayout}{\centering\captionsetup{position=top}}
\AddToHook{env/table/begin}{\TableLayout}
\AddToHook{env/table*/begin}{\TableLayout}
\AddToHook{env/thebibliography/begin}{\interlinepenalty=10000\relax}
\IfPackageLoadedTF{longtable}{%
  \usepackage{booktabs,colortbl}
  \AddToHook{env/longtable/begin}{\captionsetup{position=top}}
  \setlength{\LTcapwidth}{\textwidth}
  \newenvironment{numericaltable}[3]{%
    \fontsize{10bp}{14bp}\selectfont
    \setlength{\tabcolsep}{0.5em}
    \begin{longtable}[c]{#1}%
      \TableHead{#2}{#3}%
    }{%
    \end{longtable}%
  }
  \newcommand{\TableHead}[2]{%
    \caption{#1}\\
    \toprule
    \rowcolor{accent!8}#2\\
    \midrule
    \endfirsthead%
    \caption[]{#1 (continued)}\\
    \toprule
    \rowcolor{accent!8}#2\\
    \midrule
    \endhead%
    \bottomrule
    \endfoot%
  }
}{}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},
  pdfdisplaydoctitle=true,pdflang=en-US,colorlinks,allcolors=accent,
bookmarksnumbered=true}
\newcommand{\Running}{%
  \ifnum\PreviousTotalPages<8\relax\else
  \ifnum\value{page}>1\relax
  {\sffamily\fontsize{10bp}{14bp}\selectfont\color{secondaryink}%
    \sbox{0}{\FirstMark{2e-left}}%
  \ifdim\wd0>\linewidth\relax Section~\thesection\else\usebox{0}\fi}%
  \fi
  \fi
}
\let\FootnoteSize\footnotesize
\renewcommand{\footnotesize}{\FootnoteSize\fontsize{10bp}{14bp}\selectfont}
\renewcommand{\footnoterule}{%
  \kern-8bp
  {\color{secondaryink}\hrule width 72bp height 0.5bp}%
  \kern\dimexpr8bp-0.5bp\relax
}
\titlespacing*{\section}{0pt}{20bp}{8bp}
\titlespacing*{\subsection}{0pt}{20bp}{8bp}
\titlespacing*{\subsubsection}{0pt}{20bp}{8bp}

\titleformat{\section}
{\sffamily\fontsize{16bp}{20bp}\selectfont\bfseries\raggedright}
{\color{accent}\thesection}{10.4bp}{}
\titleformat{\subsection}
{\sffamily\fontsize{14bp}{20bp}\selectfont\bfseries\raggedright}
{\thesubsection}{9.1bp}{}
\titleformat{\subsubsection}
{\sffamily\fontsize{12bp}{16bp}\selectfont\bfseries\raggedright}
{\thesubsubsection}{7.8bp}{}
\newcommand{\Leaf}{%
  \pgfpathmoveto{\pgfpointxy{0.02}{0.02}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.98}{0.02}}{\pgfpointxy{0.98}{0.98}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.02}{0.98}}{\pgfpointxy{0.02}{0.02}}
  \pgfusepath{fill}
}
\newcommand{\Corner}{%
  \begin{tikzpicture}[x=0.2\Side,y=-0.2\Side]
    \foreach \i in {0,...,4}{
      \foreach \j in {0,...,4}{
        \ifnum\numexpr\i+\j\relax<5
        \pgfmathtruncatemacro{\tone}{100-13*(\i+\j)}
        \begin{scope}[shift={(-1-\i,\j)},
          rotate around={90*(\i+\j):(0.5,0.5)},color=accent!\tone]
          \Leaf
        \end{scope}
        \fi
      }
    }
  \end{tikzpicture}%
}
\newlength{\Side}
\newlength{\Bloom}
\newcommand{\Divider}{%
  \noindent\makebox[\linewidth][s]{%
    \color{accent}\leaders\hrule height 0.75bp\hfill
    \kern8bp
    \raisebox{\dimexpr(0.75bp-\height)/2\relax}[0pt][0pt]{%
      \begin{tikzpicture}[x=0.35355\Bloom,y=0.35355\Bloom]
        \foreach \angle in {45,135,225,315}{
          \begin{scope}[rotate=\angle]
            \Leaf
          \end{scope}
        }
      \end{tikzpicture}%
    }%
    \kern8bp
    \leaders\hrule height 0.75bp\hfill
  }\par
}
\newcommand{\Byline}[2]{%
  \par\addvspace{20bp}
  {\fontsize{13bp}{20bp}\selectfont
  {\color{accent}\bfseries#1}, #2\par}
}
\renewcommand{\maketitle}{%
  \begingroup
  \sffamily\raggedright{}
  {\fontsize{12bp}{16bp}\selectfont\color{secondaryink}\PaperDate%
    \ifdim\Side>0pt\relax
    \hfill
    \raisebox{\dimexpr\fontcharht\font`0-\height\relax}[0pt][0pt]{%
    \Corner}%
    \fi
  \par}
  \addvspace{8bp}
  {\fontsize{22bp}{28bp}\selectfont\bfseries
    \ifdim\Side>0pt\relax
    \addtolength{\linewidth}{-\dimexpr\Side+8bp\relax}
    \setlength{\hsize}{\linewidth}
    \fi
    \setlength{\rightskip}{0pt plus \linewidth}
    \setlength{\parfillskip}{0pt}
  \PaperTitle\par}
  \Byline{\CorrespondingAuthor}
  {\PaperDepartment, \PaperUniversity}
  \endgroup
}
\renewenvironment{abstract}{%
  \par\addvspace{20bp}
  \pdfbookmark[1]{\abstractname}{abstract}
  \noindent{\sffamily
    \fontsize{16bp}{20bp}\selectfont\bfseries
  \color{accent}\abstractname\par}
  \nobreak\vspace{4bp}
  \setlength{\parindent}{0pt}
  \setlength{\parskip}{8bp}
  \ignorespaces%
}{%
  \par\nobreak\vspace{12bp}
  \setlength{\parskip}{0pt}
  \nointerlineskip\Divider%
}
\fi
\iflatexml%
\usepackage{amssymb}
\usepackage{xcolor}
\definecolor{accent}{HTML}{00605A}

\newcommand{\TableHead}[2]{%
  \caption{#1}\\
  \toprule
  #2\\
  \midrule
  \endhead%
  \bottomrule
  \endlastfoot%
}
\usepackage{hyperref}
\title{\PaperTitle}
\author{\CorrespondingAuthor\\\PaperDepartment, \PaperUniversity}
\date{\PaperDate}

\theoremstyle{definition}

\newenvironment{statementblock}[3]{%
  \begin{#1}[#3]\label{thm:#2}%
    \def\End{
  \end{#1}}%
}{\End}

\fi
\begin{document}
\iflatexml\else%
\raggedbottom{}
\color{ink}
\fi

\maketitle
\begin{abstract}
  Let $a_n(p)$ count the isomorphism classes of groups of order $p^n$. Fix a finite list of polynomial systems over the integers. For every sufficiently large $n$, the leading $O(n^2)$ base-$p$ digits of $a_n(p)$ determine the number of solutions of every system over $\mathbb F_p$ for all sufficiently large primes $p$ depending on $n$. We give an explicit, very large bound on $n$. We separate the contributions of marked groups by rounding and use the resulting moments to recover incidences. No finite list of Hardy-field functions predicts this many digits on a positive upper density of primes. For prescribed positive density we obtain eventual cubic formulas of least period three for the optimal error exponent. Their nonconstant coefficients are computable for rational density targets. A separate argument using Frobenius weights gives algebraically independent subsequences on every set of primes of positive upper density.

\end{abstract}

\section{What can the first digits tell us?}

Suppose someone gives us the number of groups of order $p^n$ up to isomorphism, rounded to a few leading digits. Could we use it to count solutions of
\[
                  y^2=x^3+x+1\quad\text{over }\mathbb F_p?
\]
Here $n$ is fixed before seeing $p$. We show that every sufficiently large $n$ works. The same digits answer any fixed finite list of polynomial counting questions once $n$ is large enough for that list.

Write $a_n(p)$ for the group count. It has about $2n^3/27$ base-$p$ digits as $n$ grows, taking $p$ large first. Our input is an approximation with an explicit absolute error allowance. One can meet it by retaining $O(n^2)$ leading places. The number of operations for fixed $n$ is polynomial in the bit length of $p$. The constants preclude practical enumeration. The cost bound covers decoding alone. It does not tell us how to obtain the leading digits of the group count.

The difficulty is that the marked groups carrying the desired information contribute almost nothing to the total. We use the expansion of Nilradical~\cite{nilradical} twice. First we separate scales in the order of a group. Within one scale, different markings can still contribute to the same digit. We separate those terms by a second expansion in powers of $p^{-m}$, where $m$ grows with $n$. After clearing denominators we can round. Repeating the operation gives moments from which we recover point and line incidences.

There are two different uses of precision here. To read a point count we need enough digits to distinguish two consecutive integers after rescaling. To rule out a proposed approximation we can run the same decoder on the proposed value. Wherever that value is accurate enough, it must give the same integer.

The elliptic curve above also tests proposed formulas for the group count. A predictor accurate on a positive fraction of the primes would let us predict its trace there. The distribution theorem of Bergelson, Kolesnik and Son~\cite{bks} controls what can survive rounding. We then ask how the best precision changes with the required fraction of primes. A finite comparison argument at the end of the paper supplies the decision procedure used in that calculation.

We rely substantially on \href{https://github.com/alunik/higman-porc/blob/e44c6138fd6a72110a19563915f45a377f428398/Higman-PORC.pdf}{Nilradical, \emph{Counting groups of prime-power order}}, henceforth N, a December 2026 research draft. We use its mathematical arguments as cited, without an independent audit of its formalization. N proves eventual failure of rational formulas on primes \(1\bmod M\). Its Sections 9-12 recover incidence counts under a hypothesis of rationality at infinitely many indices. We convert that proof to a single noisy input, quantify the exponents, and change the test for rationality. N\textquotesingle s Section 15 asks for a specified non-PORC exponent, a bound on the first nonrational row, and information on \(2\bmod3\). The bounds below address these questions. They are intentionally far too large for direct enumeration. The first failing exponent is unknown.

Set \(g(n)=2n^3/27\). For nonnegative integers \(s,l\) define \(H(s,l)=(10^{80}+s+l)^{1000}\). We first prove the step that makes one input sufficient. A marked group is a finite \(p\)-group with an automorphism. Its mass is the reciprocal order of its marked automorphism group. Sum over isomorphism classes of marked groups of order \(p^n\), writing \(b_n(F)\) for total mass weighted by a statistic \(F\). Thus \(b_n(1)=a_n(p)\) by orbit-stabilizer on the automorphisms of each group. For \(a\in\mathbb F_p^\times\) let \(m_a\) be the dimension of the largest elementary abelian quotient on which the automorphism acts by \(a\), plus \([a=1]\). In particular \(\sum m_a\le n+1\).

Use statistics \(F=\prod_{j\in J} S_j\) for a finite multiset of positive integers, with \(S_j=\sum_a p^{j m_a}\) and \(l=\sum_{j\in J}j\). Let \(M_{n,D}(F)\) count the same weighted mass with an extra choice of \(a\) with \(m_a=D+1\), including \(D=-1\).

\section{A quantitative one-step decoder}\label{sec:1}

\begin{statementblock}{Theorem}{decoder}{One-step recovery}

For \(n\ge H(s,l)\), knowing \(p\) and \(b_n(F)\) within \(p^{g(n)-(s+2)n^2}\) recovers \textbf{all} \(M_{t,D}(F)\) for \(0\le t\le s\) and \(-1\le D\le t\). The assertion holds for sufficiently large primes depending on the fixed indices. The decoder takes rational linear combinations with coefficients in \(\mathbb Q(p)\) and rounds quantities within \(O(p^{-1})\) of integers. It does not branch on the input data. In particular it preserves rational formulas on any infinite set of primes after discarding finitely many primes.

\end{statementblock}

Here are details of the uniform bounds. They are included because a qualitative implication from infinitely many good indices would not supply a particular bad index. Put \(L=10^{80}+s+l\). Throughout, exponents bounding growth are in base \(p\), and constants outside powers of \(p\) may depend on the fixed indices, including \(n\).

\subsection{Exact coefficients}\label{exact-coefficients}

Use N, Proposition 15, with \(q=p\), \(B(D)=D(D+1)/2\) and \(\phi_d=\prod_{i=1}^d(1-p^{-i})\). Write

\[ W(b,D)=bB(D)-b^2-D^2,\qquad
 T_{u,\alpha,\beta}=
 \sum_{\substack{b+D=u\\ b\ge0,\ D\ge-1}}
 \frac{p^{W(b,D)+\alpha b+\beta D}}{\phi_b\phi_{D+1}}.\]

There are coefficients \(C_{R,\alpha,\beta}\) independent of \(t,D\) with

\[ M_{t,D}(F)=
 \sum_{\substack{R+b=t-D\\ R,b\ge0}}\ \sum_{\alpha,\beta}
 C_{R,\alpha,\beta}
 \frac{p^{W(b,D)+\alpha b+\beta D}}{\phi_b\phi_{D+1}} .\]

The only modification to N is in its equation (27). For a chosen label \(\lambda\), the weight of the core with restored multiplicity \(D+1\) is now \(\prod_{j\in J}(p^j V^{-j}+\sum_{a\ne\lambda}p^{jm_a})\) at \(V=p^{-D}\). It has \(V\)-degree between \(-l\) and zero. The statistic is unchanged by the central quotients there, since the multiplicities are unchanged.

For \(R\le s+1\) we can take the entire box \(|\alpha|,|\beta|\le L^{20}\), padding with zeros. All coefficients are \(O(p^{L^{20}})\) and a polynomial in \(\mathbb Z[p]\) of degree at most \(2L^{20}\) clears their denominators. Indeed the core length is at most \(R+2R(R+1)^2<L^4\). By N, Lemma 4, the exponents charging the number of cores and the extension dimensions are each below \(L^{13}\), and \(|\mathrm{GL}_{L^4}(\mathbb F_p)|\) clears the core masses. Subspace choices cost at most \(L^8\) in the exponent. In (27) the scalar powers charge products of at most two core lengths, the Möbius factor at most \(L^8\), the line product at most \((L^4+2)^2\), and the new statistic at most \(l(L^4+2)\). The \(\phi_u\) denominators divide the product \(\prod_{i=1}^{s+1}(p^i-1)\) after clearing negative powers. Multiply these two common denominators by \(p^{L^{20}}\).

\subsection{An explicit range for the tail estimate}\label{an-explicit-range-for-the-tail-estimate}

Write \(n=R+3m+\nu\), \(0\le\nu\le2\). For \(0\le R\le s+1\) the analogue of N, Lemma 16, for the supplied value \(y\) is

\[ y=\sum_{u=0}^R\sum_{\alpha,\beta} C_{u,\alpha,\beta}
 T_{n-u,\alpha,\beta}
 +O(p^{2m^3+(2\nu-5)m^2}).\]

For clarity we give the parameter accounting in N\textquotesingle s proof. A parameter here takes at most \(p\) values. Take \(A=R+1\) in N, Theorem 7. Its exceptional mass bound \(p^{g(n)-A n^2}\) holds with middle length bound \(K=L^4\) in our range.

\begin{itemize}
\tightlist
\item
  In N, Section 6, the error above (17) is at most \(100n^{8/3}\). At most \(2n^{1/3}\) sets cost at most \(4n^{8/3}\) for all paired subspace bases. Allowing \(2\lceil n^{2/3}\rceil+1\) extra parameters per commutator costs at most \(3n^{8/3}\). Powers, the mark, dimensions, chosen pairs and replacing the binomial expressions of Lemma 11 by their displayed cubic terms cost less than \(30n^2\) in total (at most four lists of \(n\) words, \(2n\) pair indices, four dimensions and the lower-degree terms). At \(\eta=10^{-6}\) the cubic gap outside (16) is at least \(10^{-14}n^3\), and for generator parameter greater than \(d/100\) inside (16) the gap exceeds \(n^3/3000\).
\item
  In N, Section 7, the error above \(g(n)-(u+\delta)n^2/800\) is at most \(100n^2\). The floors and linear term of the binomial in (19) lose at most \(2n^2\). The further costs are power and mark words, including the selected powers, and the dimensions, fewer than ten lists of \(n\) words and twenty dimensions. Thus one may take the cutoff in (20) to be \(R_0=800(A+110)\).
\item
  In Section 8 the displayed count before Lemma 13 gives \(H_{R_0}\le 20(R_0+1)\), since \(h\le R_0\) and \(h\le n\). With \(L'=A+20(R_0+1)+2\), take \(M=20L'\) and \(J_0=64L'\) there. Then \(2M+R_0+J_0\le L^4\), \(c\ge n/5\) and \(d-2M>n/2\). These substitutions leave the claimed saving even after adding the exceptional counts.
\end{itemize}

The exact sum over all \(D\) counts each mark \(p-1\) times. The approximation instead keeps only a distinguished label as in N, (28), without a factor \(p-1\). All but the stated exceptional mass have a label with middle length at most \(K\). In N\textquotesingle s notation the middle length is \(r_\lambda=n-e_\lambda-\dim C_{\lambda^2}\), where \(e_\lambda\) is the unshifted multiplicity and \(C_{\lambda^2}\) the central elementary abelian kernel of Section 9. Two such labels would force both unshifted multiplicities to be at most \(K\) because the top quotients are independent and kill the kernels. Then the quotient by one kernel has length at most \(2K\), so the kernel dimension is at most \((2K+1)^3+(2K+1)^2+2K\) by N, Proposition 3 and Lemma 4, impossible. The missing weighted terms cost at most \(p^{g(n)-A n^2+l(n+2)}\). Together with the input error this is allowed, since the coefficient of \(m^2\) in \(g(n)-A n^2\) is \(2\nu-7R-9\) and the remaining terms after the cubic and quadratic are bounded by \(100L^3(m+1)\).

Expand the retained terms by N, (22) and (25), imposing the core bound (23) before expansion. Every term with row index \(u\le R\) occurs, since \(r_\lambda\le u\). For larger row index the uncollected terms have absolute sum, at fixed integer indices, bounded by

\[ O\big(p^{W(b,D)+L^{50}(n+1)}\big),\quad b+D\le3m+\nu-1.\]

Indeed the core now has length at most \(K+2K(K+1)^2<L^{13}\), so the same Lemma 4 bounds each extension dimension and the exponent charging the cores by \(L^{40}\). The subspaces and Möbius terms cost at most \(2L^{26}\). By N, (24), the change in the coefficient of \(b\) from \(B(D)\) is at most \(2L^{40}\), and replacing the negative square of the number of added lines by \(-D^2\) costs at most \(2(L^{13}+1)(n+1)\). Drop the remaining nonpositive terms in N\textquotesingle s proof of Lemma 16, including those involving the possibly large Gaussian summation index, and charge \(l(n+2)\) for the statistic. For \(v=b+D\ge0\), N\textquotesingle s square completion bounds \(W\) by \(2v^3/27-4v^2/9+25v/24\). At \(0\le v\le 3m+\nu-1\) this is at most \(2m^3+(2\nu-6)m^2+100(m+1)\), and \(v=-1\) costs nothing. This proves the tail estimate.

\subsection{Rounding and separation}\label{rounding-and-separation}

Proceed in order of \(R\). Subtract the terms for smaller rows. Set

\[ H_\nu=W(m,2m+\nu),\qquad
 L_\nu(i)=(3i^2-(5+2\nu)i)/2,
 \quad c_\nu(i)=(i^3-(5+2\nu)i^2)/2+(B(\nu)+2\nu)i.\]

For each column let \(\omega=\alpha+2\beta\) and \(\xi=\alpha-\beta\). For \(b=m+i\) the exponent after removing \(H_\nu\) is \(-(L_\nu(i)-\omega)m+c_\nu(i)+\xi i+\beta\nu\). N, Lemma 18, applies to our padded box of \(h\le L^{41}\) columns. Choose \(P=6L^{20}\), numbering the columns by increasing \(\xi\) within each \(\omega\). Its separating row numbers are \(s_j=L_\nu(32hP+j)-\omega_j\). Put \(S=\max s_j<L^{128}\) and \(k=L^{140}\).

Multiply the residual by \(p^{-H_\nu}\phi_{m+k}\phi_{2m+\nu+1+k}\). For \(|i|\le k\) put \(X=p^{-m}\) and replace the denominator ratio by

\[ P_i(X)=\prod_{a=i+1}^k(1-p^{-a}X)
 \prod_{a=1-i}^k(1-p^{-\nu-1-a}X^2).\]

The resulting value is \(\sum_{t\le S}A_t p^{-tm}+O(p^{L^{430}-(S+1)m})\), with finitely many nonzero rows, where

\[ A_t=[X^t]\sum_{\alpha,\beta} C_{R,\alpha,\beta}
 \sum_{|i|\le k}p^{c_\nu(i)+\xi i+\beta\nu}
 X^{L_\nu(i)-\omega}P_i(X).\]

Indeed for \(|i|>k\), since \(i\le 2m+\nu+1\), the exponent after removing \(H_\nu\) is at most \(m(-i^2/2+10L^{20}(|i|+1))\le-(S+1)m\). The normalized tail has exponent at most \(-m^2+10m+4\). All \(A_t\) are \(O(p^{L^{430}})\) with common clearing polynomial \(Q\) of degree at most \(L^{430}\) by the previous denominator bound, multiplying by \(p^{10k^3}\) for the new Laurent terms.

Subtract known terms in increasing \(t\), multiply the remainder by \(Qp^{tm}\) and round. This gives \(QA_t\) exactly, since \(m>2L^{430}+1\). The rows \(s_j\) recover the columns by N, Lemma 18, whose determinant has a unique highest-degree term. This works with one and the same \(n\) at every row, even when \(\nu\) changes. Substitution in the exact coefficients formula proves the decoder. If the supplied value agrees with a rational function in \(\mathbb Q(p)\), a rounded integer here agrees eventually with the polynomial part at infinity of the rational expression being rounded. The error tends to zero and the polynomial has a fixed denominator. This proves the last claim.

\section{A single leading segment encodes point counts}\label{sec:2}

\begin{statementblock}{Theorem}{pointcount}{Recovering point counts}

Consider any fixed finite list of polynomial systems over \(\mathbb Z\). There is an explicit integer \(U\) such that, for each \(n\ge H(U,0)\), \(p\) and one approximation

\[ |y-a_n(p)|\le p^{g(n)-(U+2)n^2}\]

determine the number of solutions of every system over \(\mathbb F_p\) for every sufficiently large prime \(p\). Only rational linear operations as above, nearest-integer operations with error \(O(p^{-1})\), and one final ratio per system are needed. All constants can be constructed from the systems and \(n\). In particular a rational input of \(O_n(\log p)\) bits leads to polynomial bit cost in \(\log p\) for fixed data. The dependence on the systems and \(n\) is enormous. We give a construction of \(U\).

\end{statementblock}

\subsection{Identifying the missing multiplicities}\label{identifying-the-missing-multiplicities}

Given all \(M_{t,D}(F)\) one can sum them and divide by \(p-1\) to get \(b_t(F)\), or multiply by \(p^{j(D+1)}\) and sum to get \(b_t(FS_j)\). Consequently at lengths \(t\le B\) one can read out every moment in \(S_1,\ldots,S_{B+1}\) of total degree at most \(k\), by the following choice. Set \(B_0=B\) and

\[ B_{i+1}=H(B_i,k(B+1)),\quad U=B_{k-1},\quad k\ge1.\]

One application of the decoder gives all moments of degree at most one through \(B_{k-1}\). To advance, apply it to each moment at length \(B_i\) with target \(B_{i-1}\), using exact inputs. Every product has index sum at most \(k(B+1)\).

Let \(N_i\) count the labels with \(m_a=i\) and \(Z=\sum_{i>0}N_i\). These are linear combinations of \(p-1,S_1,\ldots,S_{B+1}\) by the Vandermonde matrix on \(1,p,\ldots,p^{B+1}\). If \(x_1,\ldots,x_d\) are distinct positive integers and \(t=r+\sum x_i-1\), the indicator of having exactly these positive multiplicities is

\[ \left(\prod_{i=1}^d N_{x_i}\right)
 \prod_{j=1}^r\frac{d+j-Z}{j}.\]

Indeed any extra label costs at least one in \(\sum_a m_a\le t+1\). Thus degree \(d+r\) suffices, independently of the sizes of the \(x_i\). This avoids one step for each partition of \(t+1\).

\subsection{A finite interpolation rule}\label{a-finite-interpolation-rule}

For \(d,c\ge1\) let \(e=d(d+3)/2\) and set \(X(d,c)=(10(c+1)+(2c+1)^e)^{9d^3}\). Suppose \(f_i\) are distinct integer-valued polynomials on \(\mathbb N^d\) of degree at most two, zero constant term and all coefficients of \(2f_i\) integral of absolute value at most \(c\). Recover the individual \(A_i\) in \(\sum_i A_i(p)p^{f_i(x)}\) by sampling at pairwise distinct positive entries bounded by \(X(d,c)\).

Indeed for \(a\) columns take \(a\) consecutive integers \(t\) starting at \(10(c+1)\) and \(x_j=t^{4d^3+(2d^2+1)j+j^2}\) for \(1\le j\le d\). Single exponents are below all pair sums. A pair sum determines both the sum of the indices and the sum of their squares by division with remainder after removing \(8d^3\). Thus distinct monomials give distinct powers. Each pairwise difference is strictly monotone in this range, since for leading degree \(b\) the derivative\textquotesingle s lower terms have absolute sum at most \(2cbt^{b-1}/(t-1)\) after doubling, below the leading term. Order columns by increasing derivative. Swapping an inversion strictly increases the degree of a determinant term, giving a unique largest degree and invertibility over \(\mathbb Q(p)\). Use all columns in the box when the occurring subset is unknown.

\subsection{From multiplicities to geometry}\label{from-multiplicities-to-geometry}

Take a prescribed system of incidences and nonincidences among \(h\) labelled points and lines in the projective plane, with at least one required incidence. Labels of the same kind may coincide. We spell out how to use the identities of N, Sections 11 and 12, because the admissibility statements alone do not give a finite decoder. Put

\[ \begin{aligned}
 w&=3+3h,& d&=\binom{h+3}2,& D&=d(d+1)/2,\\
 A&=(w+1)^3+(w+1)^2,&
 r_*&=w+(w+1)D(D+A),&
 N_*&=r_*+2r_*(r_*+1)^2+w+1,\\
 k&=d+r_*,&
 B&=r_*+d X(d,30(N_*+1)).
 \end{aligned}\]

These choices suffice in the preceding moment calculation.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  N, Proposition 22 uses a group of length \(t_0=3+h+\sum c_i\le w\), with \(c_i=1,2\) for point, line respectively. Its \(d\) scalar labels index monomials of degree at most two in \(h+1\) variables. The required mass fixes the shifted multiplicities \(\mathbf m\) and a partition of pairs of labels by equality of their products. It prescribes certain dimensions \(\theta\) of extension eigenspaces at those products. N, Lemmas 23-24 and (43) prove that this mass equals the desired configuration count times \(N_h(p)/(|\mathrm{GL}_3(\mathbb F_p)|(p-1)^h)\). Here \(N_h(p)\) counts tuples in \((\mathbb F_p^\times)^{h+1}\) separating monomials up to degree four. It is positive for large \(p\) since each excluded equality removes only \(O_h(p^h)\) tuples. Cancel the factor by computing a second mass on the same list with just one required incidence. The reference count is \((p^2+p+1)^{h-1}(p+1)\). This removes even the need to select a residue class in N\textquotesingle s formula.
\item
  Let \(R=t_0+1-|\mathbf m|\le w\), with bars denoting the sum of entries. Use N, (37), to get the moment \(M(v)\) weighting by \(p^{v\cdot\theta}\) for \(v=(R+1)z\) with distinct positive coordinates of \(z\), one per product class. For a fixed class pattern at most \(D\) coordinates occur. Each \(\theta\) is between zero and \(A\) by N, Lemma 4. Use all tuples of distinct \(z_i\) in \([1,D+A]\). The masses are coefficients of a polynomial of individual degrees at most \(A\) evaluated at \(p^{(R+1)z_i}\). Fix all indices but the last. At least \(A+1\) choices remain, so univariate interpolation recovers every coefficient in that variable for every distinct prefix. Repeat on the prefix. Thus no disjoint blocks of nodes are needed. Sum over unspecified dimensions. The right side of (37) needs only N\textquotesingle s matrix sums \(K_{r,P}(\mathbf m)\) with \(r=R+|v|\le r_*\).
\item
  In N, Lemma 21, formula (36) expands the mass with distinct positive multiplicities \(x_1,\ldots,x_d\) at length \(r+\sum x_i-1\), multiplied by \(\prod_i|\mathrm{GL}_{x_i}(\mathbb F_p)|\), in exponentials with exponents \(\sum_{i<j}P_{ij}x_ix_j+\sum_i P_{ii}\binom{x_i}2+\eta\cdot x\). The entries of \(P\) are at most \(r\), and \(\eta_i=2h_i-t_i-z_i-u_{\lambda_i}-d_i\) with \(t_i,z_i\le N_*\), \(0\le d_i\le h_i\le N_*+1\), \(u_{\lambda_i}\le r\). This uses N\textquotesingle s core truncation including \(|\mathbf m|\), so specialization back to \(\mathbf m\) retains even the signed terms needed before cancellation. The doubled coefficients are bounded by \(30(N_*+1)\). Interpolation therefore uses only lengths \(\le B\) and moments of degree \(\le k\). Group the recovered terms by \(P\), specialize to \(\mathbf m\) and divide by the corresponding general linear factors as in Lemma 21. This gives all required \(K_{r,P}(\mathbf m)\).
\end{enumerate}

\subsection{Arithmetic with incidences}\label{arithmetic-with-incidences}

Fix a projective frame with points \(O=(0,0)\), \(W=(1,1)\) and the horizontal and vertical directions at infinity. Require each of the six joins to exclude the other two points. This enforces a frame, and all such frames differ by unique projectivities. Their joins include the axes, the line at infinity and the lines \(x=1,y=1\). Construct the unit points on the axes and the direction \((1,-1)\) by joining those two unit points and meeting the line at infinity.

Represent variables by arbitrary finite points on the horizontal axis. The direction \((1,-1)\) transfers coordinates between axes. Given \(a,b\) on that axis, construct \((0,b)\), then \((a,b)\) by a vertical and horizontal, then transfer down the same diagonal direction to obtain \((a+b,0)\). For a product construct \((1,b)\) instead, meet its join with \(O\) with the vertical at \(a\), and read the height \(ab\) by horizontal transfer to the vertical axis followed by diagonal transfer. The joins and meets are defined uniquely even at zero. Split each polynomial into two with nonnegative coefficients and require that one output does or does not belong to the vertical through the other. All intermediate labels are forced. Thus the configuration count is the desired number times \(|\mathrm{PGL}_3(\mathbb F_p)|\). Take the maximum \(U\) over the fixed list of systems. This proves the assertion.

In particular the same leading segment recovers the \textbf{whole local zeta function} of any fixed quasi-projective variety \(X/\mathbb Q\), for sufficiently large \(n\) depending on \(X\). Indeed the series \(\exp(\sum_{i\ge1}\#X(\mathbb F_{p^i})z^i/i)\) counts effective zero-cycles by degree, by expanding its Euler product over closed points. Its coefficient at \(j\) is the point count of the fixed symmetric power \(\operatorname{Sym}^j X\), by identifying rational unordered tuples with Frobenius-invariant multisets. Each power can be stratified into finitely many affine systems. The trace formula gives numerator and denominator degrees bounded by the sum \(b\) of compactly supported Betti numbers, uniform away from finitely many primes by spreading out. A larger bound from fixed smooth projective strata and signed differences suffices. Decode degrees through \(2b\). Cross-multiplication gives uniqueness and linear equations recover a rational presentation. This consequence needs no oracle for extensions of the prime field.

\section{Failure on every positive-density set}\label{sec:3}

\begin{statementblock}{Theorem}{density}{Failure of finite menus}

In the formulas above take \(h=100\) and \(n_*=H(U,0)\). For every fixed \(n\ge n_*\) and any finite list of functions \(f_i\) belonging individually to Hardy fields containing \(x\) and the real constants, the primes with

\[ \min_i |a_n(p)-f_i(p)|\le p^{g(n)-(U+2)n^2}\]

have relative natural density zero.

\end{statementblock}

A Hardy field is a field of real function germs at infinity closed under differentiation. Every member has a limit in the extended reals, since the derivative is eventually zero or of fixed sign. Logarithmico-exponential functions and real algebraic branches are examples. The test allows even an arbitrary rule choosing among finitely many functions at each prime.

\subsection{Integer rigidity}\label{integer-rigidity}

If a Hardy-field function \(f\) is within \(O(1/p)\) of an integer \(z_p\) on a set of positive upper relative density among primes, and has at most polynomial growth, then eventually on that set \(z_p=P(p)\) for a single \(P\in\mathbb Q[x]\). Indeed uniform distribution modulo one along the primes is impossible. By \href{https://arxiv.org/pdf/1503.04960\#page=3}{Bergelson, Kolesnik and Son, Theorem 1.6}, \(f=P_0+h\) with \(P_0\in\mathbb Q[x]\) and \(h=O(\log x)\). Here the quotient by \(\log x\) has a limit, also seen by taking the limit of \(x h'(x)\) and integrating.

If \(h\) is unbounded, then \(|h'|>x^{-3/2}\) eventually. Indeed the comparison has an eventual sign by considering \(x^3(h')^2-1\), and the opposite inequality would be integrable. On \([X,2X]\) at most \(O(\log X)\) values of \(z_p-P_0(p)\) are possible, in a fixed rational lattice. Each gives an interval of length \(O(\sqrt X)\) by the mean value theorem. Summing dyadic bounds contradicts positive upper relative density. If \(h\) is bounded its limit belongs to that lattice and \(z_p-P_0(p)\) is eventually that constant, as required.

\subsection{The witness}\label{the-witness}

Use the equation \(y^2=x^3+x+1\). The construction needs at most \(100\) labels. The frame and directions cost fourteen, the inputs two, each of the three multiplications and two additions at most twelve, and the final vertical one. All bounds increase with \(h\). Its projective completion is an elliptic curve \(E\) with nonintegral \(j=1728\cdot4/31\), so has no complex multiplication.

Suppose one predictor succeeds on a positive upper relative density set. The predictor has polynomial growth, since \(a_n(p)\le p^{n^3}\) by N, Lemma 4, and its ratio to \(p^{n^3+1}\) has a limit. Before each rounding, the expression obtained by substituting previously recovered rational functions is again a polynomially bounded Hardy-field function. Integer rigidity makes every rounded value a rational polynomial on this set after finitely many exclusions. The decoder only uses its input via the rounded rows. Thus \(p+1-\#E(\mathbb F_p)\) agrees with a rational function there. By the Hasse bound that rational function has degree at infinity at most zero. Its values are integers, hence eventually constant on the set.

This contradicts \href{https://arxiv.org/pdf/1102.4656\#page=1}{Serre\textquotesingle s open image theorem} and Chebotarev. For arbitrarily large primes \(\ell\) the mod-\(\ell\) image is \(\mathrm{GL}_2(\mathbb F_\ell)\). A fixed trace cuts out at most \(\ell^3\) matrices in a group of order \((\ell^2-1)(\ell^2-\ell)\). The upper density is therefore zero. Taking a finite union proves the assertion. Any fixed nonzero real bivariate polynomial has, for all sufficiently large real first coordinates, finitely many real algebraic root branches, by removing repeated factors and avoiding the finitely many zeros of the leading coefficient and discriminant. This gives the algebraic-curve claim. Relative density zero among primes implies the same in each fixed reduced progression by the prime number theorem in progressions.

Finally the index \(J\) of N, Theorem 25, satisfies \(1\le J\le U+1\). Otherwise the coefficients through \(U+1\) are all rational functions on one common progression \(1\bmod M\). The exact coefficients formula gives the first decoded masses through \(U\) there, so the remaining decoding steps give a rational formula for the same elliptic trace on a positive-density subset, impossible. N, Section 14 gives the leading exponent \(g(n)-4n^2/9+O(n)\). Thus the use of only \(O(n^2)\) leading digits in our precision statement is on the quadratic scale at which N first locates nonrationality. We do not claim the optimal constant or a practical decoding threshold.

\section{From arithmetic to a family of varieties}\label{sec:4}

There is also a linear interpretation with no rounding. We first identify a particular sequence of varieties. This will let us distinguish independent answers at different indices. \href{https://www.numdam.org/item/PMIHES_2000__92__63_0.pdf\#page=5}{Du Sautoy, Corollary 1.9} already expresses each \(a_n\) in terms of point counts. We need a presentation that works also for the positive error terms.

Let \(\mathcal L_n\) parametrize triples \((\beta,T,g)\) on an \(n\)-dimensional space. Here \(\beta\) is a nilpotent Lie bracket, \(T\) a nilpotent linear map in its centroid, and \(g\) a Lie automorphism commuting with \(T\). The centroid condition is \(T[x,y]=[Tx,y]=[x,Ty]\). All conditions are polynomial, with \(\det g\ne0\). Write \(G_n(q)=|\mathrm{GL}_n(\mathbb F_q)|\). Then

\[                   G_n(p)a_n(p)=\#\mathcal L_n(\mathbb F_p)\]

for all sufficiently large primes depending on \(n\).

\subsection{Why one can change the coefficient ring}\label{why-one-can-change-the-coefficient-ring}

For fixed length and large \(p\) the \href{https://www.sciencedirect.com/science/article/pii/S0021869311007009}{Lazard correspondence} identifies our groups with finite nilpotent Lie rings, equivalently nilpotent Lie algebras over \(\mathbb Z_p\) of finite module length. We use the equivalence with maps. It respects centrality, abelian subobjects and elementary quotients, also directly by the bracket and commutator formulas. Choose a module type \(\bigoplus_i R/\pi^{d_i}\) over the discrete valuation ring \(R\) with uniformizer \(\pi\). We compare \(R=\mathbb Z_p\) and \(R=\mathbb F_p[[t]]\).

For fixed integral polynomials and fixed valuation thresholds, any Boolean combination of tests \(v(f)\ge b\) has the same normalized Haar measure over these two rings for all large \(p\). Here and below all variables lie in the valuation ring. To see this, take an embedded log resolution in characteristic zero for the product of the nonzero polynomials. Spread the smooth charts, strict normal crossings, monomial expressions up to units, and Jacobian divisor over \(\mathbb Z[1/M]\). For \(p\nmid M\), change variables on the complement of the divisors, whose omitted zero loci have measure zero. Properness lifts integral points, and the resolution is an isomorphism on this complement. Above each residue point use local étale coordinates adapted to the divisors. Hensel lifting identifies its tube with a residue polydisc. The valuations of the polynomials and the Jacobian are the same linear forms in the coordinate valuations over both rings. The measure for a coordinate of positive valuation \(a\) is \((1-p^{-1})p^{-a}\) in both, and a specified unit residue has measure \(p^{-1}\). This proves the comparison, the same change of variables as in \href{https://rcluckers.perso.math.cnrs.fr/prints/Igusa.pdf\#page=229}{Denef\textquotesingle s formula}. If powers of \(\pi\) occur in the tests but the measured answer is independent of the uniformizer, integrate an additional variable with valuation one in place of \(\pi\), then divide by its measure.

A bracket and a mark on this module are arrays of residues in the target cyclic factors. Take arbitrary lifts in \(R\). Well-definedness on each source relation, Jacobi, vanishing of brackets of length \(n+1\), and compatibility of maps are polynomial congruences in the lifts and \(\pi\). An endomorphism is invertible just when it is so modulo \(\pi\). Thus multiplying the measured probabilities by the numbers of possible residue arrays gives identical counts. Divide by the order of the additive module\textquotesingle s \(R\)-linear automorphism group, itself compared by the same tests. Summing over types gives the marked mass in both rings. The second ring amounts to a vector space with nilpotent operator \(T\) giving the action of \(t\). Bilinearity over the ring says exactly that \(T\) is in the centroid. Changing vector space basis gives the asserted denominator \(G_n\).

\subsection{Which other counts transfer}\label{which-other-counts-transfer}

The argument compares bounded finite diagrams as well. For a fixed list of module types, arrows are arrays with linear source relations and bracket and mark tests. Surjectivity is tested modulo \(\pi\), injectivity on the socle killed by \(\pi\). Exactness of a short sequence follows from these tests, zero composite and the lengths. On the socle use the basis \(\pi^{d_i-1}\) in the individual factors. Reading socle coefficients only divides by fixed powers of \(\pi\), which can be cleared in every test. Thus all the following specifications have the same counts after the change of ring.

\begin{itemize}
\tightlist
\item
  The elementary top is \(A/(\pi A+[A,A])\). The space \(K_a\) above \((g-a)\) times this top and the central socle eigenspace \(Z_a\) of eigenvalue \(a\) are obtained by linear algebra. The kernel called \(C_a\) in N is \(Z_a\cap K_a\). All dimensions, inclusions and choices of ordered bases of subspaces are rank tests on residue matrices. On the socle, for example, centrality is tested by bracketing with each generator and taking socle coefficients. One can sum over any fixed number of scalar labels, including repetitions, and impose the multiplicities \(m_a\). Expanding \(F\) and stratifying by these multiplicities therefore compares its weighted sums using only nonnegative powers of \(p\).
\item
  Existence of a label with \(e_\lambda>n/2\) and \(r_\lambda\le K\) also uses just rank tests. The characteristic polynomial on the elementary top has degree at most \(n\). Its gcd with its derivatives through order \(\lfloor n/2\rfloor\) is either constant or a power of one linear factor. In the second case the next-to-leading coefficient recovers the only candidate for \(\lambda\), since \(p>n\). Test both inequalities at that candidate. Polynomial gcd and the preceding linear algebra use finitely many rational charts in bounded dimensions. Split by pivots and clear the nonzero denominators.
\item
  Marked central extensions with fixed scalar kernel use a short exact sequence, centrality, and the specified kernel mark. Having fixed the quotient and kernel, divisor factors for the middle objects are the orders of their changes of basis. Thus the count is the sum of reciprocals of the orders of the automorphism groups fixing both ends. All diagram comparisons follow by dividing the coordinate counts by the basis changes at the unfixed vertices, exactly as for a single group.
\end{itemize}

After this transfer the objects and arrows are matrices over the residue field. Each count is a sum of \(\#X(\mathbb F_p)\) times rational functions of \(p\) positive for large \(p\), for constructible sets \(X\) over \(\mathbb Q\). In particular the basis-change denominators are now just \(G_i(p)\) for the specified lengths \(i\). This positivity will be used only before any inclusion-exclusion.

\section{Every fixed point count from the pure parts of one variety}\label{sec:5}

\begin{statementblock}{Theorem}{pure}{Recovering pure components}

For every finite list of varieties \(X/\mathbb Q\), and \textbf{every} sufficiently large \(n\), the functions \(p\mapsto\#X(\mathbb F_p)\) are \(\mathbb Q(p)\)-linear combinations of the pure weight parts of \(\#\mathcal L_n(\mathbb F_p)\). The equalities hold away from finitely many primes. This describes a mathematical decomposition. Obtaining the weight parts is more information than knowing one numerical value. The preceding arithmetic decoder did not need them.

\end{statementblock}

\subsection{Projection in place of rounding}\label{projection-in-place-of-rounding}

Work with rational combinations over \(\mathbb Q(p)\) of point-count functions, identifying functions agreeing on all large primes. Fix a prime \(\ell\) for cohomology. By resolution and induction on dimension, each constructible set of dimension \(d\) is a signed combination of smooth projective varieties of dimension at most \(d\) for point-count purposes. By the trace formula and \href{https://www.numdam.org/item/PMIHES_1974__43__273_0/}{Deligne\textquotesingle s purity theorem}, their counts are sums of virtual characters of weights from \(0\) to \(2d\). We use geometric Frobenius and write \(p\) also for the Tate character of weight two. Distinct weights are independent over \(\mathbb Q\) in this description. Indeed Chebotarev and Brauer-Nesbitt identify a virtual representation by its traces on large primes, and a constituent of weight \(w\) has Frobenius eigenvalues of complex absolute value \(p^{w/2}\). This also proves independence for signed expressions after clearing a common polynomial denominator.

Expand rational multipliers at infinity and grade by \textbf{half} the weight. Multiplication by \(p\) translates the grade by one. Series are bounded above and have finitely many terms in each bounded interval. This expansion is well defined, since a polynomial denominator is invertible as a Laurent series at infinity. An expression \(R(p)\#X(\mathbb F_p)\) has grades at most \(\deg_\infty R+\dim X\). For a sum of such expressions with eventually positive multipliers, a numerical bound \(O(p^a)\) implies there are no grades above \(a\). In fact on primes splitting the fields of definition of all top components, Lang-Weil attains the indicated leading exponent of each nonempty summand with positive coefficient. These primes exist by Chebotarev. We do \textbf{not} infer this grade bound for general signed errors from their numerical size.

The \(\mathbb Q(p)\)-span of the pure parts of any one point count is stable under taking individual grades or truncating below a fixed grade. Indeed expand each rational multiplier and keep the indicated finitely many monomials. We prove that the decoder can work entirely in this span, up to the final normalization of the incidence counts.

\subsection{Bounding the two ends of the coefficients}\label{bounding-the-two-ends-of-the-coefficients}

For fixed core bound \(d\), the coefficients obtained by summing over cores in N, (27), can be separated by \textbf{each} possible integer \(\theta_{Y,\eta}(A_0)\). Here \(A_0\) has length at most \(d\), the single chosen label is \(\lambda\), \(\eta=\lambda^2\) and \(Y\le C_\eta(A_0)\). Use N, Lemma 2, in the form

\[ \theta_{Y,\eta}(A_0)=\theta_\eta(B)-\dim Y,\quad B=A_0/Y.\]

Put \(D=(d+2)^4\). For every \(0\le j\le D\), multiplication of the summand by \(p^{j\theta_\eta(B)}\) can be implemented by adjoining \(j\) marked central extensions of \(B\) by a line of weight \(\eta\). Indeed by N, (2)-(3), the marked extension classes number \(p^{\dim H_\eta(B)}\) and each has \(p^{e_\eta(B)}\) shears. The ratio is exactly \(p^{\theta_\eta(B)}\). For the quotient construction, give \(Y\) a basis, divide by \(G_{\dim Y}\), and include the quotient map to a variable \(B\), dividing by basis changes on \(B\). All quotient identifications cancel that extra choice. Independent extensions multiply their conditional masses, even when the automorphisms of \(A_0\) permute the choices. This follows directly from orbit-stabilizer with the diagrams above.

Since \(0\le\theta_\eta(B)\le D\) by N, Lemma 4, Vandermonde inversion on \(1,p,\ldots,p^D\) selects each dimension. We get the following two consequences.

\begin{itemize}
\tightlist
\item
  With \(j\) extensions the positive diagram mass summing \(w(A_0)p^{j\theta_\eta(B)}\) over \(\lambda,A_0,Y\), fixing all other dimensions and allowing up to \(l\) further scalar labels, is at most \(O(p^{10(d+2)^3+l+jD})\) by N, Lemma 4 and counting subspaces by spanning tuples. Positivity gives the same upper grade. The inverse uses the coefficients of \(\prod_{i\ne a}(Z-p^i)/(p^a-p^i)\) to select dimension \(a\). Each coefficient has degree at infinity at most zero. Thus the selected sum has upper grade at most \(10(d+2)^3+l+D^2\). We allow this loss even though the numerical sum can be much smaller.
\item
  A common denominator for these selected sums after the transfer is \(G_{d+1}^{D+3}\prod_{0\le i<j\le D}(p^j-p^i)\). Indeed \(G_b\) divides \(G_{d+1}\) as polynomials for every \(b\le d+1\), and there are at most \(D+3\) changes of basis. After multiplication all grades are nonnegative, since what remains is a polynomial combination of ordinary point counts.
\end{itemize}

For \(R\le s+1\) take \(d=L^4\). Including the monomial factors and \(\phi_u\) from (27) as in the one-step argument, the upper grade and degree of a common denominator giving only nonnegative grades are both below \(L^{60}\). In particular this bound does not depend on the ambient \(n\). The smaller box for \(\alpha,\beta\) is unchanged, since those indices come from the dimensions themselves.

\subsection{A signed tail with a grade bound}\label{a-signed-tail-with-a-grade-bound}

Repeat the one-step argument on the exact input \(b_n(F)\). The mass omitted by the cutoff \(r_\lambda\le K\) is the difference between two \textbf{positive} diagram counts. The first counts groups with no label satisfying both \(e_\lambda>n/2\) and \(r_\lambda\le K\). The second counts a label with \(e_\lambda\le n/2\) and \(r_\lambda\le K\). The latter is a subcount of the former by uniqueness. Both transfer, and N, Theorem 7 bounds each by \(p^{g(n)-(R+1)n^2+l(n+2)}\). Thus this is also a grade bound.

For the other tail \(b+D\le3m+\nu-1\) of the one-step argument, take the core bound \(d=L^{13}\) in the diagram calculation. Separate all dimensions first. The factor \(p^{W(b,D)}\) and the remaining scalar factors retain exactly their previous exponent estimates as upper grades, since \(\phi_j\) and its inverse have degree zero at infinity. The new loss from the selected core sums fits on replacing \(L^{50}(n+1)\) by \(L^{110}(n+1)\). The cubic and quadratic gaps therefore give the very same tail bound in grades.

In the separation step replace \(L^{20}\) by \(L^{60}\) for the coefficient size and denominator degree only. The same bound \(L^{430}\) works for the common denominator \(Q\) of all \(A_t\) and their upper grades, with \(QA_t\) having nonnegative grades. After subtracting the previously recovered terms and multiplying by \(Qp^{tm}\) the error has strictly negative grades. \textbf{Keep the nonnegative grades.} This gives \(QA_t\) in the indicated linear span, hence every required column. This works with any exact \(b_n(F)\) in the span. Since \(a_n=\#\mathcal L_n/G_n\) belongs to it, iteration and interpolation put all the required incidence masses in the span.

\subsection{Removing the last scalar linearly}\label{removing-the-last-scalar-linearly}

For a system with configuration size \(h\) the mass gives \(N_h(p)\#X(\mathbb F_p)\) up to rational factors. By inclusion-exclusion over the excluded monomial equalities and Smith normal form as in N, (43),

\[ N_h(p)=(p-1)^{h+1}+
 \sum_{i=0}^h(p-1)^i Z_i(p)\]

where each \(Z_i\) is a signed sum of point counts of products of fixed groups of roots of unity. Indeed a monomial system of positive rank \(s\) leaves \(h+1-s\) free coordinates, and a nonzero Smith value \(b\) contributes \(\#\mu_b(\mathbb F_p)\). These finite counts have grade zero.

For a variety of dimension at most \(d\) we now recover its grades in descending order \(d,d-1/2,\ldots,0\). Formally the induction assertion at each grade concerns \textbf{every fixed} such variety, with cutoff allowed to depend on it. It suffices to treat affine systems by stratification. Take grade \(h+1+v\) in \(N_h\#X\). The desired grade \(v\) occurs with coefficient one. Every other term is a higher grade of \(X\) or of its product with a fixed finite scheme of roots of unity. Each such product still has dimension at most \(d\). The induction applies to this finite list, taking a maximum of cutoffs. At the top grade there are no correction terms. This proves the linear interpretation.

\section{Algebraic independence and the dimensions required}\label{sec:6}

\begin{statementblock}{Theorem}{independence}{Independence on sets of primes}

Every unbounded set of indices contains a sequence \(n_1<n_2<\cdots\) such that the functions \(a_{n_i}(p)\) are algebraically independent over \(\mathbb Q(p)\) on \emph{every} set of primes of positive upper relative density. More precisely, every nonzero polynomial relation on a finite prefix holds on a set of primes of relative density zero. The sequence can be taken arbitrarily sparse.

\end{statementblock}

Separately, suppose \(a_n(p)\) is expressed for all large primes as a finite \(\mathbb Q(p)\)-linear combination of point counts of varieties of dimension at most \(d_n\). With no restriction on their number,

\[                    d_n=\Omega((\log\log n)^{1/9}).\]

\subsection{Separating weights on a component}\label{separating-weights-on-a-component}

Fix any finite collection of the representations in use, semisimplify them, include the Tate character, and take their joint algebraic monodromy group \(G\) over \(\overline{\mathbb Q}_\ell\). Thus \(G\) is the Zariski closure of the simultaneous Galois image. Write \(G^0\) for its identity component. We use \href{https://doi.org/10.1155/S1073792898000142}{Rajan, Theorem 3}, as \href{https://arxiv.org/pdf/2611.12541\#page=12}{stated for the rational base field in Theorem 3.2}, in the following form. Work over a finite extension of \(\mathbb Q_\ell\) defining the finitely many representations and equations. The joint representation is continuous and unramified outside finitely many primes. A closed conjugation-stable condition on Frobenius holding at a positive upper relative density of primes contains a full geometric component of \(G\). For traces with rational multipliers, clear denominators first. A nonzero polynomial in the Tate character cannot vanish on a component since that character has infinite image on \(G^0\).

Suppose the character of \(\mathcal L_n\) is invariant on a component \(C\) under right translation by a subgroup \(H\le G^0\) in the kernel of the Tate character. Then all its grades are separately invariant there. Indeed fix \(h\in H\) and a large prime\textquotesingle s geometric Frobenius \(g\) or a conjugate in \(C\). For all \(j=1\bmod [G:G^0]\) we have \(g^j\in C\) by Lagrange\textquotesingle s theorem. The character difference at \(g^jh\) and \(g^j\) is a sum of polynomials in \(j\) times eigenvalues of \(g\) raised to \(j\), by Jordan form. Restricting to this progression cannot identify eigenvalues of different weights, since their complex absolute values differ. Independence of distinct exponential polynomials separates each weight. This follows by applying powers of the shift minus one frequency to kill that frequency while preserving nonzero terms at the others. Hence each difference vanishes at \(j=1\). Frobenius conjugates are Zariski dense, proving the assertion.

\subsection{A fresh ramified prime}\label{a-fresh-ramified-prime}

Assume the earlier functions are algebraically independent on every component, starting with just the Tate character. Choose a prime \(r\ge5\), different from \(\ell\), outside the ramification of their representations. Let \(E\) have equation \(y^2=x^3-3x+2+r\). Its discriminant is \(-432r(r+4)\) and its \(c_4\) is a unit at \(r\), so it has multiplicative reduction there. Its \(j\)-invariant is nonintegral. By Serre its first cohomology has algebraic image \(\mathrm{GL}_2\), and by Tate uniformization inertia at \(r\) contains a nontrivial unipotent on this cohomology, after at most an unramified quadratic extension.

Choose any sufficiently large new index for the linear recovery of \(\#E\). Enlarge the joint group to include this index and \(E\). Each new component maps onto a component of the earlier group, since the projection is surjective and maps identity components onto identity components. Let \(H\) be the identity component of its kernel. The image of \(H\) on \(H^1(E)\) contains \(\mathrm{SL}_2\). Indeed inertia at \(r\) was trivial on the earlier representations, so a power of the inertia element above lies in \(H\) and still acts by a nontrivial unipotent. The image is normal in \(\mathrm{GL}_2\), and conjugates of a nontrivial unipotent generate \(\mathrm{SL}_2\).

If a nonzero polynomial relation held on any component, at a generic point of that component it would give a nonzero univariate polynomial for the new count by the induction assumption. Its coefficients are fixed on the right \(H\)-coset. A regular function on the connected coset taking values in a finite set is constant. The rational Tate denominator is constant and generically nonzero on each such coset, so the character of \(\mathcal L_n\) is invariant, first generically and then identically there. Weight separation and the linear recovery make \(\#E\) invariant as well. This is impossible, since the trace of an invertible two-by-two matrix times a variable element of \(\mathrm{SL}_2\) is nonconstant. Diagonal and elementary unipotent matrices already test all four entries. This proves the induction, and algebraic Chebotarev proves the density statement.

\subsection{A lower bound on geometric complexity}\label{a-lower-bound-on-geometric-complexity}

Use the affine part \(E^*\) of \(y^2=x^3+x+1\), and encode \((E^*)^b\) by \(b\) copies with a shared frame, hence \(h\le100b\). From the incidence proof the \(\mathbb Q(p)\)-span of the pure components of \(\#\mathcal L_n\) contains \(N_h\#(E^*)^b\) as soon as \(n\ge H(U,0)\) with this \(h\). No recursion to remove \(N_h\) is needed. The largest grade of \(N_h\) is \(h+1\) with coefficient one. Its other terms have grade at most \(h\) and are Tate shifts of finite-image characters.

Let \(V=H^1(E)\). Grade \(h+1+b/2\) of this product contains \(p^{h+1}\operatorname{tr}(V^{\otimes b})\) with sign \((-1)^b\), because \(\#E^*=p-\operatorname{tr}(V)\). No other term can cancel \(\operatorname{Sym}^b V\) up to this twist. Every other term uses fewer than \(b\) factors of \(V\), Tate shifts and finite-image representations. On a finite extension killing the latter, the image on \(V\) is still Zariski dense in \(\mathrm{GL}_2\). Its \(b\)-th symmetric power is irreducible, and its restriction to \(\mathrm{SL}_2\) has highest weight \(b\).

If \(a_n\) has the asserted low-dimensional presentation, its pure grades and all grades in their rational span are sums of Tate shifts of constituents of smooth projective cohomology in dimension at most \(d_n\). Indeed multiply by \(G_n\) and apply the same grade projection. By \href{https://arxiv.org/pdf/1205.3463\#page=4}{Hodge-Tate comparison} the Hodge-Tate weights in that cohomology lie in an interval of length \(d_n\), a bound inherited by subquotients and unchanged by Tate shifts. But \(\operatorname{Sym}^b V\) has weights at both ends of an interval of length \(b\), so \(d_n\ge b\).

Finally \(D=O(h^4)\) and \(A=O(h^3)\), so \(r_*,k=O(h^9)\), \(\log B=O(h^{10}\log(h+2))\) and the recursion gives \(\log\log H(U,0)=O(k+\log\log(B+2))=O(h^9)\). Taking \(b\) a suitably small constant times \((\log\log n)^{1/9}\) proves the bound. It is a restriction on \textbf{linear} descriptions in varieties of bounded dimension. Multiplication of counts may raise the dimension.

\section{A computable precision profile}\label{sec:7}

We use \hyperref[sec:comparison]{the finite comparison table} for simultaneous identities on Frobenius classes.

N, Theorem 25, optimizes a polynomial error exponent on progressions \(1\bmod M\). We ask how many primes a predictor can keep when the required precision increases. The following algorithm also determines the integer \(J\) of that theorem in principle. It does not evaluate the associated real constant terms or decide endpoint attainment.

Fix a row \(R\ge0\). Write \(n=R+3m+\nu\) as in the decoder. For every sufficiently large \(n\) require

\[       |a_n(p)-f(p)|\le p^{H_\nu-m^2/2}.\]

The maximum upper relative density of successful primes is a computable rational independent of \(n\), separately for each rule below.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Choose one Hardy-field function, or a menu of at most \(b\) such functions for fixed \(b\), choosing the best at each prime.
\item
  Allow an arbitrary finite menu.
\item
  Choose one such function per residue class of any fixed modulus.
\end{enumerate}

Every maximum is attained as a natural density by rational functions over \(\mathbb Q\), even by their polynomial parts. The functions may depend on \(n\). At a gap after row \(R\) we are asking for a specified accuracy, not equality of rounded digits at an arbitrary carry.

\subsection{Exact data between consecutive rows}\label{exact-data-between-consecutive-rows}

Form the vector \(V_R\) of all coefficients \(C_{u,\alpha,\beta}\) for \(F=1\) through \(u=R\). These are the Laurent coefficients of N, (27), with the sign of the second exponent reversed. For fixed \(R\) each coordinate is effectively a rational linear combination over \(\mathbb Q(p)\) of point counts for all large primes. Indeed the core bound makes every sum in (27) finite in its dimension parameters. The rank tests, marked extensions and Vandermonde inversion in the coefficient construction recover the summand for each dimension tuple. No purity bound on the remainder is needed.

If \(V_R\) is known rationally on a set of primes, sum its terms \(C_{u,\alpha,\beta}T_{n-u,\alpha,\beta}\). The omitted tail divided by \(p^{H_\nu}\) is \(O_n(p^{-m^2+10m+4})\), so this rational predictor succeeds there for large \(p\). Conversely the displayed accuracy recovers \(V_R\) by the separating rows. At row \(R\) the extra normalized error is at most \(p^{-m^2/2}\), still negligible after multiplication by the clearing polynomial and \(p^{Sm}\) for fixed \(R\) and large \(m\). At earlier rows \(H\) is larger by order \(m^2\) per row, by its formula. Thus each rounding is within \(O_n(p^{-1})\) of the required integer. For a Hardy predictor successful on a positive upper density set, the integer-rigidity argument applies at each rounding on that same set. Consequently \(V_R\) agrees there with a single rational vector, up to finitely many primes. A finite union of zero-density exceptions has no effect.

\subsection{Computing the optimum}\label{computing-the-optimum}

Clear a common polynomial denominator of the vector to obtain signed integer point counts. Apply the finite comparison table jointly, taking a common Galois quotient \(G\). On each element record its polynomial vector if all coordinates have labels, otherwise leave it blank. Divide back by the common denominator when using the labels. This handles rational matches because a rational function integral infinitely often has zero proper part. A fixed rational vector can match outside its labeled classes only on a set of density zero.

Count elements with multiplicity one, not conjugacy classes. Divide by \(|G|\) the sum of the \(b\) largest label frequencies, the total nonblank count, or the sum of the largest frequency within each fiber of \(G\to G^{\rm ab}\), respectively. These are the requested maxima. In the last case further cyclotomic information splits a fiber uniformly and cannot improve the answer. The conductor of the maximal abelian subfield suffices. The formulas also prove attainment.

The first \(R\) for which the kernel of \(G\to G^{\rm ab}\) does not have one common nonblank label is exactly \(J\). Indeed a progression \(1\bmod M\) can isolate this kernel by Kronecker-Weber, and every such progression samples every element of the kernel up to conjugation with positive density. A common modulus suffices for the finitely many coordinates. Termination of this search follows already from N, Theorem 25, without the quantitative cutoff in our decoder.

\subsection{Exact cubics for a prescribed density}\label{exact-cubics-for-a-prescribed-density}

Fix one of the three rules and any target upper relative density \(0<\delta\le1\). Write \(E_n\) for the infimum of real exponents \(e\) allowing success at error \(p^e\) on that density of primes or more. Let \(j\) be the first row where the table maximum drops below \(\delta\). It exists. Already at \(R=U+1\) for the elliptic witness no rational vector can fit a positive-density set by the multiplicity formula and the incidence decoder. Row zero is rational by N, Section 14.

\begin{statementblock}{Theorem}{profile}{The precision profile}

For each \(\nu=0,1,2\) there is an integer \(t_\nu\) and a finite real \(d_\nu\) such that for every sufficiently large \(m\)

\[            E_{j+3m+\nu}=H_\nu(m)-t_\nu m+d_\nu.\]

The least eventual period of the cubic formulas is three. All nonconstant coefficients can be computed for rational \(\delta\). In fact one finite table of rational breakpoints works simultaneously for all densities and menu sizes for these coefficients.

\end{statementblock}

This extends the argument of N, (45). Its simple subtraction step would be invalid here if the earlier coefficients and the critical one could choose different predictors on the same prime.

\textbf{Finding the critical coefficient.} Take the finite Laurent rows \(A_t\) from the rounding argument at \(R=j\) with this \(\nu\). Start with \(V_{j-1}\) and append the \(A_t\) in order through \(S\), applying the comparison table after each addition. Let \(t_\nu\) be the first step taking the maximum below \(\delta\). It exists because the separating matrix recovers the entire row. These are finite rational linear combinations of the same point counts after clearing denominators. Take the union of the tables through the elliptic cutoff. No menu needs more entries for this calculation than the number of distinct labels. This gives the asserted finite list of breakpoints.

\textbf{Preserving the choice.} Denote the data just before that step by \(W\) and the critical component by \(A_*\). Define \(d_\nu\) as the infimal exponent for the following fixed problem, independent of \(m\). Each entry of the rule now supplies a rational vector \(w(p)\) and a Hardy function \(h(p)\). A prime is successful only when the \textbf{same} eligible entry satisfies

\[                 W(p)=w(p),\quad |A_*(p)-h(p)|\le p^e .\]

This exponent is bounded above by taking the optimal preceding labels and \(h=0\). It is bounded below by \(-\deg Q-1\), where \(Q\) clears the denominator of \(A_*\). Indeed any smaller error makes \(Qh\) within \(O(1/p)\) of an integer wherever the entry succeeds. On a positive upper density set \(h\) then has polynomial growth by the Hardy limit property. Integer rigidity gives a rational label for \(A_*\) on that same set apart from finitely many primes. Entries succeeding on sets of upper density zero can be discarded. This would contradict the drop at the critical step.

Write \(Z_m=\phi_{m+k}\phi_{2m+\nu+1+k}\) and let \(D_m(W)\) be the rational linear contribution from earlier rows and earlier Laurent terms, undoing the normalization for the latter. The expansion gives

\[ Z_m p^{-H_\nu+t_\nu m}(a_n-D_m(W))=A_*+O_m(p^{C-m})\]

for fixed \(C\) independent of \(m\). Since \(Z_m\) tends to one, converting an entry to \(D_m(w)+p^{H_\nu-t_\nu m}h/Z_m\) proves the upper bound on the infimum for large \(m\). Absorb constant factors in an arbitrarily small increase of exponent.

Conversely take a successful rule with exponent \(H_\nu-t_\nu m+e\), where \(e\) is bounded above by a fixed constant larger than the trivial upper bound on \(d_\nu\). Work separately on each entry\textquotesingle s success set of positive upper density. All preceding rows round correctly there. Even at the last preceding Laurent step the additional error after clearing denominators is \(O_m(p^{\deg Q'+e-m})\) for a fixed common clearing polynomial \(Q'\). Integer rigidity successively supplies one rational vector \(w\) for that entry. The scaled difference between its predictor and \(D_m(w)\) is a Hardy function attaining the fixed problem at exponent \(\max(e,C-m)\) plus any positive slack. The eligible entries, including residue assignments, are unchanged. Thus \(d_\nu\le\max(e,C-m)\), forcing \(e\ge d_\nu\) for large \(m\).

Finally with \(x=n-j\) the cubic is

\[ \frac{2x^3}{27}-\frac{4x^2}{9}
 -\left(\frac{\nu(\nu+5)}{18}+\frac{t_\nu}{3}\right)x+O(1).\]

The linear terms for zero and two cannot coincide, since \(7/9\) is not a multiple of \(1/3\). A period coprime to three would identify them. The constants and attainment at equality remain unknown.

There is a second termination consequence. For any fixed exponent \(n\) apply the same table to \(\#\mathcal L_n\) and divide by \(G_n\). The count \(a_n\) is PORC exactly when each abelian fiber carries a single common nonblank label. The rational quotients on these fibers are polynomials by integrality. Finitely many exceptional primes can each be isolated by including them in the modulus. Thus the explicit cutoff in the elliptic argument would allow enumeration of the entire finite set of PORC exponents. The algorithm is impractically large, and no numerical enumeration is claimed.

\section{How to compute the comparison table}\label{sec:comparison}

Here are the details of the finite comparison used in the precision profile. After clearing common denominators, the input consists of finitely many signed integer sums of point counts. We need a single finite Galois group on which each sum either has a polynomial label or agrees with any given rational function only on a set of primes of density zero. The exceptional set may depend on the function. Finitely many exceptional primes do not affect the calculation.

\paragraph{Constructing a finite quotient.}
In characteristic zero express the counts by smooth projective models and subtraction. Resolve a projective closure of each integral piece, identify a common dense open, and treat the two complements in lower dimension. All charts and identities spread out away from an effective finite set $S$ containing 2. For effectivity one may enumerate models and stratifications with inverse charts. Ideal membership, the Jacobian criterion and clearing denominators certify the finite data. By stratifying projective space into affine cells and using the compact Betti bounds of Wan and Zhang~\cite[Theorem 1.1.2]{wan}, compute an upper bound $B$ for the total cohomology dimension including absolute multiplicities.

The trace formula and smooth proper base change give differences of traces of 2-adic representations unramified outside $S$. Add the character $\chi$ taking geometric Frobenius to $p$ and choose a stable lattice. Take the compositum of all Galois extensions of $\mathbb Q$ of degree at most $4^{(B+1)^2}$ unramified outside $S$. This contains the extension given by reduction modulo four, without having to compute the lattice. The enumeration is effective by the local discriminant bound and Hermite--Minkowski. Denote the resulting finite quotient by $G$ and its kernel by $H$.

\paragraph{Testing a label.}
Fix a coset $xH$ and a trace difference $f$. A possible identity $f=P(\chi)$ determines $P$ uniquely since $\chi$ has infinite image on the coset. A growth bound $O(p^d)$ for the original counts is immediate from the charts. Interpolate the only possible polynomial at $d+1$ good primes in the specified conjugacy class. Chebotarev guarantees that the search ends.

To check the identity form the direct sum $\sigma$ of the cohomology representations and the powers $\chi^i$ for $0\le i\le d$. Let $\mathcal A$ be the $\mathbb Z_2$-span of $\sigma(H)$. It is an algebra of rank at most $(B+d+1)^2$. The kernel of reduction on $H$ in $\mathcal A/2\mathcal A$ is normal in the full Galois group, since conjugation preserves $\mathcal A$. Its fixed field has degree at most $|G|2^{(B+d+1)^2}$. We need reduction in this algebra, which may differ from reduction of the matrix entries.

Enumerate the Galois extensions unramified outside $S$ up to this larger bound and take good primes representing each conjugacy class in each extension. Test the proposed equality on those mapping to the chosen class in $G$. In particular, for the unknown fixed field just described, conjugates of the tested Frobenius elements meet every kernel coset in $xH$. Their matrices span $\sigma(x)\mathcal A$ modulo two and hence over $\mathbb Z_2$ by Nakayama's lemma. The trace difference with the proposed polynomial is linear on these matrices, so the tests suffice.

\paragraph{Why a missing label contributes zero density.}
An integer count agreeing infinitely often with a rational function over $\mathbb Q$ agrees there eventually with its polynomial part, since the latter has bounded denominators. Suppose $f-P(\chi)$ does not vanish identically on a coset and choose $x$ there where it is nonzero. In the joint compact image of the representations, $\chi$ and $G$, every $h$ in the image of $H$ is congruent to the identity modulo four. The difference at $xh^z$ is analytic in $z\in\mathbb Z_2$ by the matrix logarithm and exponential. It is nonzero at zero. Strassmann's theorem gives only finitely many zeros. For fixed odd $z$, the map $h\mapsto h^z$ preserves Haar measure since it permutes every finite 2-group quotient. Integrating over $h$ and odd $z$ gives measure zero for the zero set in the coset. Its conjugates form a closed null set, so finite-quotient Chebotarev gives upper density zero by approximation from above. Applying the argument coordinate by coordinate yields the simultaneous table.

\section*{Contributions and review}
The author directed the research and contributed ideas that shaped the proof strategy. OpenAI coding agents developed the arguments, examined related work and prepared the manuscript. An independent AI reader checked the quantitative bounds and the transfer of marked extension diagrams against the cited Nilradical manuscript. We rely on its results without independently verifying them. There has been no external peer review or formal verification. Human mathematical review is pending.

\raggedright{}
\bibliographystyle{alphaurl}
\bibliography{references}
\end{document}